\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{thm-restate}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\poly}{n^{O(1)}}
\newcommand{\chvd}{\textsc{Chordal Vertex Deletion}}
\title{A Single-Exponential Algorithm for\\Chordal Vertex Deletion}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={A Single-Exponential Algorithm for Chordal Vertex Deletion}}
\begin{document}
\maketitle
\begin{abstract}
For \chvd{} with deletion budget $k$, we improve the $2^{O(k\log k)}\poly$ running time of Cao and Marx to $80^k\poly$.
We also give a deterministic $2^{O(k)}\poly$-time algorithm for counting minimum deletion sets.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6.2 generated the proof of Theorem~\ref{thm:main}.
GPT-6.3 Astra simplified the proof and wrote this manuscript.

\section{Introduction}

A \emph{hole} is an induced cycle of length at least four.
A graph is \emph{chordal} if it has no hole.
In \chvd{}, we seek a set $D$ of at most $k$ vertices of a given graph $G$ such that $G-D$ is chordal.
We allow the input to specify a set of protected vertices that $D$ must avoid.

\begin{restatable}{theorem}{mainresult}\label{thm:main}
Given an $n$-vertex graph, a set of protected vertices and a nonnegative integer $k$, one can find a minimum deletion set of size at most $k$ or report that none exists in time $80^k\poly$.
One can also count the minimum deletion sets of size at most $k$ in time $2^{O(k)}\poly$.
Both algorithms are deterministic.
\end{restatable}

Marx~\cite{marx} first proved that \chvd{} is fixed-parameter tractable in the deletion budget $k$.
Cao and Marx~\cite[Theorem~1.1]{cm} obtained a running time of $2^{O(k\log k)}\poly$ for \chvd{} by setting both edge modification budgets to zero in their algorithm for Chordal Editing.
For every fixed graph $H$, \chvd{} without protected vertices can be decided in time $2^{O(k)}\poly$ on graphs excluding $H$ as a topological minor~\cite{kim}.
Guillemot~\cite{g} left open whether \chvd{} admits a $2^{O(k)}\poly$-time algorithm on general graphs.
\Cref{thm:main} gives an affirmative answer with a running time of $80^k\poly$.

For disjoint compression, Guillemot~\cite[Theorem~1]{g} gave an $O((L+1)^{3t}t^2n^4)$-time algorithm, where $X$ is a given protected set of size $t$, $G-X$ is chordal, the deletion budget is $t-1$, and $L$ is the length of a longest induced path in $G-X$.
The running time in \cref{thm:main} is independent of $L$.
We use the gluing criterion of W{\l}odarczyk~\cite[Proposition~4.12]{w} for \chvd{} parameterized by treewidth.
The dynamic program in \cref{sec:dp} builds on W{\l}odarczyk's use of graphic matroids and representative families~\cite[Lemmas~4.18 and~4.22]{w}.

\section{Reduction to lists on cliques}\label{sec:reduction}

We reduce \cref{thm:main} to a family of instances in which the removal of a
specified set of protected vertices leaves a chordal graph.
The main difficulty will be to describe how a solution intersects a large
clique of the chordal graph.

All graphs are finite, simple and undirected unless specified otherwise.
For a graph $F$ and $U\subseteq V(F)$, let $F[U]$ denote the subgraph induced
by $U$ and let $F-U:=F[V(F)\setminus U]$.
Write $F-u$ for $F-\{u\}$ and identify a component with its vertex set
when taking intersections or induced subgraphs.
For $u\in V(F)$, let $N_F(u)$ and $N_F[u]$ denote the open and closed
neighborhoods of $u$, respectively.
A vertex \emph{sees} another vertex if the two are adjacent, and
\emph{misses} it otherwise.
Two disjoint vertex sets are \emph{anticomplete} if no edge joins them.
Fix an ordering of the input vertices and break all ties deterministically.

In an instance $(F,P_0,k)$, a \emph{solution} is a set
$D\subseteq V(F)\setminus P_0$ of size at most $k$ such that $F-D$ is chordal.
Here $P_0$ is the set of protected vertices.
For the empty graph the unique minimum solution is $\emptyset$.
For $k=0$, return $\emptyset$ with count one if $F$ is chordal, and report
infeasibility with count zero otherwise.
We give a chordality test in \cref{lem:tree}.
In the remaining cases we may cap $k$ at $n:=|V(F)|$.

\subsection{Compression and short holes}\label{sec:compress}

We first describe how to partition the solutions of $(F,P_0,k)$ given
a set $M\subseteq V(F)$ of size at most $k+1$ such that $F-M$ is chordal.
The set $M$ may meet $P_0$.

\begin{enumerate}
\item For each vertex of $M$, branch on deleting or keeping the vertex.
Only vertices outside $P_0$ may be deleted.
Let $J$ be the set deleted in $M$ and let $X:=M\setminus J$.
Delete $J$ from $F$ and protect $X$.
\item In the current graph find a hole of length at most nine, if one exists,
by enumerating tuples of four to nine vertices.
Order the unprotected vertices of the hole as $w_1,\ldots,w_q$.
For each $i\in\{1,\ldots,q\}$ make a branch deleting $w_i$ and protecting
$w_1,\ldots,w_{i-1}$.
If $q=0$, discard the branch.
Repeat until there is no such hole.
\end{enumerate}

Each deletion decreases the available budget by one.
Omit choices exceeding the budget and discard a branch if $F[X]$ is
nonchordal, since all vertices of $X$ must survive.
Let $Z_0$ be the set of all vertices deleted on a branch reaching the end
of step~2, including $J$.
Let $G:=F-Z_0$, let $P$ consist of all vertices protected in $G$, and let
$b:=k-|Z_0|$.
We call $X\subseteq P$ the set of \emph{terminals}, write $t:=|X|$, and call
$H:=G-X$ the \emph{host}.
Since $H$ is an induced subgraph of $F-M$, the host $H$ is chordal.
Every hole of $G$ has length at least ten.
If $H$ is empty, then $G=F[X]$ is chordal and the only residual solution is
$\emptyset$.

We will use the partition both to find an optimum and to count optima.

\begin{lemma}\label{lem:partition}
Every solution $D_0$ of $(F,P_0,k)$ reaches exactly one leaf
$(G,P,b)$ of the branching in \cref{sec:compress}.
At that leaf $Z_0\subseteq D_0$ and $D_0\setminus Z_0$ is a solution of
$(G,P,b)$. Conversely, every solution $D$ of $(G,P,b)$ extends to
a solution $Z_0\cup D$ of $(F,P_0,k)$ reaching that leaf.
If $D_0$ is minimum, then $D_0\setminus Z_0$ is minimum at the leaf.
\end{lemma}
\begin{proof}
Fix $D_0$. Step~1 forces $J=D_0\cap M$.
At each occurrence of step~2, the current hole must contain a vertex of
$D_0$, since otherwise the hole survives in $F-D_0$.
Let $i$ be the least index with $w_i\in D_0$.
Choosing a smaller index would delete a vertex outside $D_0$, and choosing
a larger index would protect $w_i$.
Thus precisely branch $i$ preserves $D_0$.
Every step~2 deletes a new vertex, so the process reaches a leaf.
The remaining set $D_0\setminus Z_0$ avoids $P$, has size at most $b$,
and leaves $F-D_0$.

Conversely, $Z_0\cup D$ avoids $P_0$, has size at most $k$, and leaves
$G-D$. The protections at each step force the first deleted vertex on
each chosen hole to be the one specified on the branch.
Hence $Z_0\cup D$ reaches the given leaf.
In particular a smaller residual solution would give a smaller solution
than $D_0$ by adjoining $Z_0$.
\end{proof}

To obtain $M$ for optimization, order the input vertices as $v_1,\ldots,v_n$.
For $0\le i\le n$, let $F_i$ be the graph induced by the first $i$ vertices,
with the original protections restricted to $V(F_i)$.
Start with $D_0=\emptyset$ on $F_0$.
Given a solution $D_{i-1}$ on $F_{i-1}$, use
$M:=D_{i-1}\cup\{v_i\}$ on $F_i$.
Indeed, $F_i-M=F_{i-1}-D_{i-1}$ is chordal and $|M|\le k+1$.
Take a smallest extension returned by the leaves as $D_i$.
If no extension exists, even the full input is infeasible, since restricting
a full solution to $V(F_i)$ would leave an induced subgraph of a chordal
graph. Thus \cref{lem:partition} reduces optimization to solving the
leaves. For counting we will use just one fixed $M$ on the full input in
\cref{sec:count}.

\subsection{Clique trees and lists}\label{sec:tree}

We describe how to decompose the host $H$ at a leaf.
A \emph{clique tree} of a nonempty graph $H$ is a tree $T$ with one node
per maximal clique of $H$. Let $K_i$ be the clique, or \emph{bag}, at node $i$.
For every $u\in V(H)$ we require the node set
$T_u:=\{i\in V(T):u\in K_i\}$ to induce a connected subtree.
We also write $T_u$ for the subtree itself.
For distinct $u,w\in V(H)$, we have $uw\in E(H)$ if and only if
$T_u\cap T_w\ne\emptyset$, since every edge belongs to a maximal clique.

We recall the construction of $T$ to specify the decomposition used below.

\begin{lemma}\label{lem:tree}
In polynomial time one can test chordality and, for a nonempty chordal
graph $H$, construct a clique tree with at most $|V(H)|$ nodes.
\end{lemma}
\begin{proof}
Call a vertex \emph{simplicial} if its neighbors form a clique.
We first prove by induction on $|V(H)|$ that every noncomplete chordal
graph $H$ has two nonadjacent simplicial vertices.
The assertion is vacuous for at most one vertex.
For nonadjacent vertices $u,w$, choose an inclusion-minimal set
$S\subseteq V(H)\setminus\{u,w\}$ separating $u$ from $w$.
Let $C_u,C_w$ be the components of $H-S$ containing $u,w$.
Every $s\in S$ sees a vertex in each of $C_u,C_w$, since restoring $s$
connects $u$ to $w$.
If $s,s'\in S$ were nonadjacent, a shortest $s$--$s'$ path with interior
in $C_u$ and one with interior in $C_w$ would form a hole.
Both paths are induced and their interiors are anticomplete.
Hence $S$ is a clique.

For each $C\in\{C_u,C_w\}$ the graph $H[C\cup S]$ is smaller than $H$.
If $H[C\cup S]$ is complete, choose any vertex in $C$.
Otherwise the induction hypothesis gives two nonadjacent simplicial
vertices of $H[C\cup S]$, at least one in $C$ because $S$ is a clique.
A chosen vertex in $C$ has no neighbors outside $C\cup S$ and is
therefore simplicial in $H$. The choices in $C_u$ and $C_w$ are nonadjacent.

Now repeatedly find and remove a simplicial vertex by testing all
neighborhoods. Failure certifies nonchordality by the induction and the
fact that a complete graph has only simplicial vertices.
If all vertices are removed, reinsertion in reverse order preserves
chordality, since a hole through a reinserted vertex would have a chord
between its two neighbors on the hole.

Start a clique tree with the first reinserted vertex as a singleton bag.
When reinserting $u$, let $C$ be the neighbors of $u$ already present.
Choose a bag containing $C$, which exists because $C$ is a clique.
If the bag equals $C$, replace it by $C\cup\{u\}$.
Otherwise attach $C\cup\{u\}$ as a leaf to the chosen bag.
The only new maximal clique is $C\cup\{u\}$, and only $C$ itself can
cease to be maximal. For every $w\in C$ the new occurrence is at or next
to a bag containing $w$, preserving connectedness.
This construction also works for $C=\emptyset$.
Each insertion adds at most one bag and all tests take polynomial time.
\end{proof}

For each bag $K$ of a clique tree of $H$, we construct a list
$\mathcal L_K$ of subsets of $K\setminus P$ of size at most $b$.
We call a listed subset a \emph{mask}.
The required guarantee is
\begin{equation}\label{eq:coverage}
 D\cap K\in\mathcal L_K
 \quad\text{for every inclusion-minimal solution $D$ of $(G,P,b)$.}
\end{equation}
A list may contain masks that do not extend to any solution.
We will use the gluing criterion in \cref{sec:join} to enforce chordality
when combining the lists in \cref{sec:dp}.

Requiring coverage only for inclusion-minimal solutions is useful even
for one large clique.
Listing all subsets of size at most $b$ could take $n^{\Theta(b)}$ time.
In \cref{sec:lists} we use the minimality of $D$ to find a small
collection of differences of neighborhoods that together identify
$D\cap K$. In \cref{sec:runtime} we will bound the cost of generating
the lists and show how to interrupt the construction to obtain the
base $80$.

\section{Constructing the list for one clique}\label{sec:lists}

We prove \cref{eq:coverage} for one fixed bag $K$ of the clique tree
from \cref{sec:tree}.
Root $T$ at the node $\rho$ with $K_\rho=K$. The root is chosen afresh
for each list. For a nonempty subtree $T'$ let $\operatorname{top}(T')$
be its unique node of minimum depth. Indeed, the path between two
incomparable nodes contains a common ancestor of smaller depth.
For $u\in V(H)$ let $h_u:=\operatorname{top}(T_u)$.
Write $[i,j]$ for the node set of the path in $T$ from $i$ to $j$,
and $(i,j]:=[i,j]\setminus\{i\}$.

A \emph{row} is a subset of $K$.
For $i\in V(T)$ let $R_i:=K_i\cap K$.
For $u\in V(G)$ let $R(u):=N_G[u]\cap K$.
The closed neighborhood includes a vertex of $K$ in its own row.
For $a\in K$ the subtree $T_a$ contains $\rho$, so $R_j\subseteq R_i$
whenever $i\in[\rho,j]$.
Moreover, $R(u)=R_{h_u}$ for every $u\in V(H)$.
Indeed, $a\in R(u)$ if and only if $T_a$ meets $T_u$.
The path from $\rho$ to any node of $T_a\cap T_u$ passes through $h_u$.

\subsection{Two properties of induced paths}

We first relate paths in $H$ to paths in $T$.
For nonadjacent $w,z\in V(H)$, let $\Gamma(w,z)$ be the node set of the
shortest path in $T$ from $T_w$ to $T_z$, including both endpoints.
The path is unique since $T_w,T_z$ are disjoint connected subtrees of a tree.
We call $\Gamma(w,z)$ the \emph{bridge} between $T_w$ and $T_z$.

The next lemma explains how a vertex on an unknown induced path can be
located using only its endpoints.

\begin{lemma}\label{lem:bridge}
Let $w=w_0,w_1,\ldots,w_q=z$ be an induced path in $H$ with $q\ge2$.
Let $\Gamma:=\Gamma(w,z)$ and $h:=\operatorname{top}(\Gamma)$.
Then
\begin{enumerate}
\item $\Gamma\subseteq\bigcup_{i=1}^{q-1}T_{w_i}$,
\item $T_{w_i}\cap\Gamma\ne\emptyset$ for $0\le i\le q$, and
\item if $h_{w_i}\notin\Gamma$, then $w_i\in K_h$.
\end{enumerate}
\end{lemma}
\begin{proof}
Consecutive vertices have intersecting subtrees.
Hence the union for $1\le i\le q-1$ is connected and meets both
$T_w$ and $T_z$. Every connected node set meeting both subtrees contains
$\Gamma$, proving part~1.

The endpoint subtrees meet $\Gamma$ by definition.
Suppose $T_{w_i}$ misses $\Gamma$ for some $0<i<q$.
Let $C$ be the component of $T-\Gamma$ containing $T_{w_i}$.
There is a unique node $y\in\Gamma$ adjacent to $C$.
The union of $T_{w_j}$ over $j<i$ meets $\Gamma$ at the $w$-end and
meets $C$ because $T_{w_{i-1}}$ meets $T_{w_i}$.
Thus the union contains $y$. Similarly the union over $j>i$ contains $y$.
Consequently $K_y$ contains $w_j,w_{j'}$ with $j<i<j'$, giving a chord.

For part~3, take $y\in T_{w_i}\cap\Gamma$ by part~2.
Both $h_{w_i}$ and $h$ lie on $[\rho,y]$, and $[h,y]\subseteq\Gamma$.
If $h_{w_i}\notin\Gamma$, then $h_{w_i}$ is strictly above $h$.
Hence $h\in[h_{w_i},y]\subseteq T_{w_i}$.
\end{proof}

We next identify rows whose difference contains a prescribed deleted
vertex and no surviving vertex of $K$.
Fix an inclusion-minimal solution $D$ of $(G,P,b)$ and let $A:=K\setminus D$.
The choice of $D$ is for the analysis only.
For each $v\in D\cap K$, the graph $G-(D\setminus\{v\})$ has a hole by
minimality, and every such hole contains $v$ since $G-D$ is chordal.
Choose a shortest one, denoted by $C_v=(v,u_1,\ldots,u_{\ell-1},v)$.
We have $\ell\ge10$ by \cref{sec:compress}.
Call the path $u_1,\ldots,u_{\ell-1}$ the \emph{rim} of $C_v$.

The next lemma shows that we can start the rim at an endpoint whose row
agrees with all the middle rows on $A$.

\begin{lemma}\label{lem:rim}
For $v\in D\cap K$, define $U:=A\cap\bigcap_{i=1}^{\ell-1}R(u_i)$.
One of the two orientations of the rim of $C_v$ satisfies
\begin{equation}\label{eq:rim}
 u_1\notin K,\qquad R(u_i)\cap A=U\quad(1\le i\le\ell-3).
\end{equation}
Every vertex in $U$ is adjacent to all rim vertices.
\end{lemma}
\begin{proof}
For $a\in A$ let $I_a:=\{i:a\in R(u_i)\}$.
Since $a$ sees $v$, membership of $a$ in the rim forces $a=u_1$ or
$a=u_{\ell-1}$. In these two cases $I_a$ is $\{1,2\}$ or
$\{\ell-2,\ell-1\}$, respectively, by inducedness of $C_v$.

Suppose $a$ is outside $C_v$. If consecutive elements $i,j$ of $I_a$
satisfy $j\ge i+2$, then $a,u_i,\ldots,u_j,a$ is a hole in $G-D$.
Thus $I_a$ is an interval when nonempty.
For nonempty $I_a$ put $i:=\min I_a$.
If $2\le i\le\ell-2$, then $v,u_1,\ldots,u_i,a,v$ is an
induced cycle of length $i+2\ge4$ in $G-(D\setminus\{v\})$.
Indeed, $v$ misses $u_2,\ldots,u_i$ and $a$ misses $u_1,\ldots,u_{i-1}$.
The choice of $C_v$ implies $i+2\ge\ell$.
Consequently if $1\notin I_a$ then $I_a\subseteq\{\ell-2,\ell-1\}$.
Reversing the rim shows that if $\ell-1\notin I_a$ then
$I_a\subseteq\{1,2\}$.

Thus every nonempty proper $I_a$ lies at one end of the rim.
Suppose $a,a'\in A$ have nonempty intervals at opposite ends, with
$i:=\max I_a\le2$ and $j:=\min I_{a'}\ge\ell-2$.
Neither $a$ nor $a'$ lies among $u_i,\ldots,u_j$, even if one is a rim
endpoint, by the endpoint cases above.
Since $aa'$ is an edge and the only contacts with $u_i,\ldots,u_j$ are
at $u_i$ for $a$ and at $u_j$ for $a'$, the cycle
$a,u_i,\ldots,u_j,a',a$ is a hole in $G-D$, a contradiction.

Orient the rim so that every nonempty proper $I_a$ is contained in
$\{\ell-2,\ell-1\}$. Only the vertices with $I_a=\{1,\ldots,\ell-1\}$
contribute to $R(u_i)\cap A$ for $1\le i\le\ell-3$.
None is a rim vertex, so all see every rim vertex.
Finally, $u_1$ survives and cannot lie in $A$, since $I_{u_1}$ would
equal $\{1,2\}$.
\end{proof}

For the rest of \cref{sec:lists} use the orientation in \cref{eq:rim}
and let $e:=u_1$ for the vertex $v$ under consideration.
We have $v\in R(e)$, whereas $v\notin R(u_i)$ for $2\le i\le\ell-2$.
In particular $v\in R(e)\setminus R(u_2)\subseteq D\cap K$.
More generally, we can use any row $R$ with $R\cap A=U$ and $v\notin R$
in place of $R(u_2)$.

The algorithm does not know $C_v$.
We will first obtain a set $P_1$ of at most $b$ vertices and at most $b+t$
families of rows, each ordered by inclusion.
For each $v\in(D\cap K)\setminus P_1$, either one family contains a set
$F$ with $v\in F\subseteq D$, or $e$ belongs to $X\cup(P_1\setminus D)$.
We will handle the second possibility by comparing a bounded number of
rows in \cref{sec:fixed}.

\subsection{A search on paths in a tree}\label{sec:search}

We describe a common search procedure for the two constructions of rows.
The search selects vertices from $V(H)\setminus P$, marks nodes of $T$,
and assigns to some terminals $x\in X$ a single path $[\rho,y_x]$.
A \emph{requirement} specifies a set $B$ of selectable vertices, a nonempty
path $\Pi$ of $T$ with $p:=\operatorname{top}(\Pi)$, an indication of whether
marks are allowed, and optionally a terminal $x$.
The requirement is \emph{covered} if at least one of the following holds.
\begin{itemize}
\item A vertex of $B$ has been selected.
\item Marks are allowed and a node in $\Pi$ has been marked.
\item The requirement specifies $x$, and $x$ has an assigned path containing $p$.
\end{itemize}
Each choice can cover several requirements. A \emph{cover} is a set of
selections, marks and path assignments covering all requirements.

Given upper bounds on the numbers of selected vertices and marks, start
with all three collections empty.
If all requirements are covered, output the current choices.
Otherwise take an uncovered requirement whose $p$ has maximum depth.
Create one child for each vertex of $B$ by selecting that vertex, one child
marking $p$ if marks are allowed, and one child assigning $[\rho,p]$ to
$x$ if $x$ is specified and still unassigned.
Omit choices exceeding a bound. A node with an uncovered requirement
and no allowed choice fails.

We will need both an arbitrary cover and a cover whose selected vertices
all lie in a specified solution.

\begin{lemma}\label{lem:exchange}
Let $D'\subseteq V(H)\setminus P$.
If a cover within the bounds exists with all selected vertices in $D'$,
the search has a successful leaf with all selected vertices in $D'$.
\end{lemma}
\begin{proof}
Maintain a completion of the partial choices to a cover of the stated kind.
Let $(B,\Pi)$ be the uncovered requirement selected by the search,
with top $p$. If the completion selects a vertex of $B$, follow the child
selecting that vertex. The vertex belongs to $D'$.

Suppose instead the completion uses a mark $y\in\Pi$.
The mark at $y$ has not been placed yet, since the requirement is uncovered.
Consider any other uncovered path $\Pi'$ using $y$ as a mark.
Both $p$ and $\operatorname{top}(\Pi')$ lie on $[\rho,y]$.
By the choice of $p$, the node $\operatorname{top}(\Pi')$ is at or above
$p$. Hence $p\in[\operatorname{top}(\Pi'),y]\subseteq\Pi'$.
Replacing the completion mark $y$ by $p$ therefore preserves coverage.

In the remaining case the completion assigns a path to the specified
terminal $x$ through $p$. No path has yet been assigned to $x$.
All other uncovered requirements using that assigned path have their tops
on the same path at depth at most that of $p$.
Shortening the assigned path to $[\rho,p]$ therefore preserves coverage.
In all cases the choices already made still cover every previously covered
requirement. The number of choices increases at each step and is bounded
by the sum of the two allowances and $t$, so the maintained completion
leads to a successful leaf.
\end{proof}

\subsection{Paths from the clique to a terminal}\label{sec:arms}

We construct $P_1$ and the nested families promised after \cref{lem:rim}.
For $x\in X$, consider an induced path in $H$ starting with
$v_0\in K$, $e_0\notin K$ and ending at a vertex $z$ adjacent to $x$.
Require every internal vertex to miss $x$.
If $e_0=z$, additionally require $v_0$ to miss $x$.
Call such a path an \emph{arm} for $x$.

For each tuple $(x,v_0,e_0,z)$ specifying at least one arm, make one
requirement. We can test the tuple in polynomial time.
Take $x\in X$, $v_0\in K$, $e_0\in V(H)\setminus K$ and $z\in V(H)$
with $v_0e_0,xz\in E(G)$.
For $e_0=z$ accept exactly when $v_0$ misses $x$.
For $e_0\ne z$, also require $v_0z,e_0x\notin E(G)$ and distinct
$v_0,e_0,z$.
Find a shortest $e_0$--$z$ path in $H-v_0$ with internal vertices
outside $N_G(v_0)\cup N_G(x)$.
If a path exists, prepending $v_0$ gives an induced arm, since
$v_0$ has only the neighbor $e_0$ on the path.
Conversely any arm supplies such a path.

In the requirement for $(x,v_0,e_0,z)$, let $B:=\{v_0,e_0\}\setminus P$.
Specify the terminal $x$ exactly when $v_0x\notin E(G)$.
Define the tree path and the mark option as follows.
\begin{itemize}
\item If $e_0=z$, let $\Pi:=\{h_{e_0}\}$ and forbid marks.
\item Otherwise let $a$ be the last node of $T_{v_0}$ on $[\rho,h_z]$.
Since $\rho\in T_{v_0}$ and $T_{v_0}\cap T_z=\emptyset$,
the bridge $\Gamma(v_0,z)$ equals $[a,h_z]$.
Let $\Pi:=(a,h_z]$ and allow marks.
\end{itemize}
In particular, a path assigned to $x$ need only reach
$p=\operatorname{top}(\Pi)$.

We first prove that a solution provides enough choices to cover every
arm requirement.

\begin{lemma}\label{lem:arms}
If $(G,P,b)$ has a solution, the arm requirements have a cover with at
most $b$ selected vertices, at most $b$ marks and at most one root path
per terminal.
One can find a cover within these bounds or certify its absence in time
$4^{2b+t}\poly$.
\end{lemma}
\begin{proof}
Let $D$ be a solution. Select all vertices of $D$ and mark all nodes
in $\{h_u:u\in D\}$. We show that any arm meeting $D$ is covered.
An arm with a single edge can only meet $D$ at $v_0$ or $e_0$,
both offered in $B$ when unprotected.
For a longer arm, let $u$ be a deleted path vertex.
By \cref{lem:bridge}, $T_u$ meets $[a,h_z]$.
If $h_u\in(a,h_z]$, the mark $h_u$ suffices.
Otherwise the path from $h_u$ to a node in $T_u\cap[a,h_z]$ contains
$a$, since $h_u$ is an ancestor of every node in $T_u$.
Then $u\in K_a$ and $v_0\in K_a$.
An induced arm contains only two vertices equal or adjacent to $v_0$,
namely $v_0$ and $e_0$. Hence $u\in B$.

Now fix $x\in X$ having at least one arm disjoint from $D$.
For every such arm the start $v_0$ misses $x$.
For a single edge this follows from the definition.
For a longer arm, an edge $xv_0$ would complete a hole in $G-D$ because
all internal vertices miss $x$.
Thus all starts lie in the clique $K\setminus D$ and belong to one
component $C$ of $(H-D)-N_G(x)$, where removal ignores vertices
outside $H-D$.
All vertices of each such arm except $z$ are in $C$.
In particular each end $z$ sees both $x$ and a vertex of $C$.
If two ends $z,z'$ were nonadjacent, a shortest $z$--$z'$ path with
interior in $C$ would complete a hole with $x$ in $G-D$.
Hence the ends form a clique of $H$.

Choose a bag containing all the ends for $x$ and assign to $x$ the path
from $\rho$ to that bag. For each end $z$ the assigned path contains
$h_z$, hence also the required top $p$.
Together with the selections and marks from $D$, these assignments
cover every requirement.

Apply \cref{lem:exchange} with all unprotected vertices allowed.
Each node has at most four children and each step consumes one of at
most $2b+t$ choices. The tuple tests and the work per node are polynomial.
\end{proof}

Run the search of \cref{lem:arms} until the first success.
If there is no success the leaf is infeasible.
Fix the cover obtained, with selected vertices $P_1$, marked nodes
$Y_1$ and paths $[\rho,y_x]$ for the assigned terminals $x$.
We have made no deletion decisions in the construction of $\mathcal L_K$.
In particular the algorithm does not assume $P_1\subseteq D$.

For each $y\in Y_1$ form the family
$\{R_i\setminus R_y:i\in[\rho,y]\}$.
For each assigned terminal $x$ form the family
$\{R_i\setminus R(x):i\in[\rho,y_x]\}$.
There are at most $b+t$ families, each nested by inclusion because the
rows $R_i$ decrease down any root path.
The next lemma is the reason one arbitrary cover suffices.

\begin{lemma}\label{lem:comparison}
Let $D$ be any inclusion-minimal solution of $(G,P,b)$ and
$v\in(D\cap K)\setminus P_1$.
Let $e=u_1$ be the endpoint from \cref{eq:rim}.
If $e\notin X\cup(P_1\setminus D)$, one of the nested families
contains a set $F$ satisfying $v\in F\subseteq D\cap K$.
\end{lemma}
\begin{proof}
Since $e$ survives, the hypothesis implies $e\in V(H)\setminus P_1$.
The hole $C_v$ meets $X$ since $H$ is chordal.
Let $x$ be the first terminal along $u_1,\ldots,u_{\ell-1}$ and
let $z$ be its predecessor.
The subpath from $v$ through $e$ to $z$ is an arm for $x$.
Indeed, $e\notin K$ by \cref{lem:rim}, and all internal vertices miss
$x$ by inducedness of $C_v$.
If $z=e$, then $x=u_2$ misses $v$ as required.
Neither $v$ nor $e$ belongs to $P_1$, so the cover uses a mark or
the assigned path for $x$.

We claim $h_e\in[\rho,p]$ in both cases.
For $e=z$ we have $h_e=p$.
For $e\ne z$ let $a$ be the last node of $T_v$ on $[\rho,h_z]$.
The bridge $\Gamma(v,z)$ contains $a$.
By \cref{lem:bridge}, some internal arm vertex belongs to $K_a$.
As $v\in K_a$ and the arm is induced, the only possible internal
vertex in $K_a$ is $e$. Thus $h_e\in[\rho,a]\subseteq[\rho,p]$.

First suppose the requirement is covered by a mark $y\in Y_1$.
Then $e\ne z$ since single-edge arms forbid marks, and $y\in(a,h_z]$.
By the choice of $a$, we have $v\notin R_y$.
Since $h_e\in[\rho,y]$, the family for $y$ contains
$F:=R_{h_e}\setminus R_y=R(e)\setminus R_y$.
Every vertex in $U$ sees $z$ by \cref{lem:rim}, so
$U\subseteq R_{h_z}\subseteq R_y$.
As $R(e)\cap A=U$, we have $F\cap A=\emptyset$ and $v\in F$.

Otherwise the path assigned to $x$ contains $p$, and $v$ misses $x$
by the requirement for the arm. Since $h_e\in[\rho,p]$, the family
for $x$ contains $F:=R(e)\setminus R(x)$.
Every vertex in $U$ sees $x$, so again $F\cap A=\emptyset$ and $v\in F$.
\end{proof}

\subsection{Comparisons with a known endpoint}\label{sec:fixed}

We now construct comparisons for the case $e\in X\cup(P_1\setminus D)$
in \cref{lem:comparison}.
Branch on each vertex of $P_1$ in order, either deleting or retaining it.
Let $S$ be the deleted subset and let $a_0:=b-|S|$.
Use the graph $G-S$ and protect $P\cup(P_1\setminus S)$.
Keep the original $T$, the subtrees $T_u$ and the rows relative to $K$
unchanged, even when $S$ intersects $K$.

We construct new requirements for \cref{sec:search}.
Enumerate the following choices in $G-S$.
\begin{enumerate}
\item Choose an induced path $J'$ of the form $(e,v_0,f)$ or
$(e,v_0,f,x')$ with $e\in X\cup(P_1\setminus S)$, $v_0\in K\setminus S$
and $x'\in X$ when present.
\item Choose distinct nonadjacent vertices $w,z$ of $H-S$ outside $J'$.
Require $w$ to see exactly the first vertex of $J'$ on $J'$ and
$z$ to see exactly the last vertex of $J'$ on $J'$.
\item Let $\Gamma:=\Gamma(w,z)$ and $h:=\operatorname{top}(\Gamma)$.
Choose $E\subseteq K_h\setminus S$ with $|E|\le2$ and
$\{w,z\}\cap K_h\subseteq E$.
\end{enumerate}
Test for a $w$--$z$ path in $H-S$ disjoint from $J'$ with all internal
vertices anticomplete to $J'$ and all vertices in $K_h$ belonging to $E$.
For the test remove the vertices of $J'$, the vertices of $K_h\setminus E$
and all neighbors of $J'$ other than $w,z$.
A shortest path in the remaining graph is induced, so a successful test
gives a hole together with $J'$ and the two edges to $w,z$.
The number of tuples and the time per test are polynomial.

For each successful test use the path $\Pi:=\Gamma$ with marks allowed,
no terminal option, and the vertex set
$B:=(\{v_0,f\}\cup E)\setminus(P\cup P_1)$.
Run the search with at most $a_0$ selections and $a_0$ marks.
Retain every successful leaf, writing $Q$ for the selected vertices and
$Y$ for the marked nodes at that leaf.
On each branch commit to deleting a vertex as soon as the search
selects it for $Q$.
For the final comparisons use the family
\begin{equation}\label{eq:fixedrows}
 \mathcal R:=\{R(u):u\in X\cup(P_1\setminus S)\}
               \cup\{R_y:y\in Y\}.
\end{equation}
Since $|P_1|\le b$, we have $|\mathcal R|\le t+a_0+|Y|$.

The next lemma guarantees one common choice of $S,Q,Y$ for all the
vertices of $D\cap K$ still to be identified.

\begin{lemma}\label{lem:fixed}
Let $D$ be an inclusion-minimal solution and choose $S=D\cap P_1$.
Some successful leaf has $Q\subseteq D\setminus S$.
At every such leaf, if $v\in(D\cap K)\setminus(S\cup Q)$ and no set
$F$ from \cref{sec:arms} satisfies $v\in F\subseteq D\cap K$, there are
$R,R'\in\mathcal R$ with $R\cap A=R'\cap A$ and $v\in R\setminus R'$.
\end{lemma}
\begin{proof}
First select $D\setminus S$ and mark $\{h_u:u\in D\setminus S\}$.
Both sizes are at most $a_0$.
For each successful test the hole obtained from a shortest path and $J'$
must meet $D\setminus S$.
On $J'$ only $v_0,f$ can be deleted, since $e$ and the optional $x'$
survive. On the host path a deleted $u$ either has $h_u\in\Gamma$
or belongs to $K_h$ by \cref{lem:bridge}. In the second case $u\in E$
by the test. Thus the selections and marks cover every requirement.
By \cref{lem:exchange} with $D'=D\setminus S$ we obtain the claimed leaf.

Fix such a leaf and a vertex $v$ satisfying the hypotheses.
Since $v\in D\setminus S$, we have $v\notin P_1$.
By \cref{lem:comparison} the endpoint $e$ of $C_v$ belongs to
$X\cup(P_1\setminus S)$. Hence $R:=R(e)$ belongs to $\mathcal R$,
contains $v$, and satisfies $R\cap A=U$.
If $u_i\in X$ for some $2\le i\le\ell-3$, take $R':=R(u_i)$.
Then \cref{eq:rim} gives $R'\cap A=U$, and $v$ misses $u_i$.

Suppose now that $u_2,\ldots,u_{\ell-3}$ all belong to $V(H)$.
Use $w:=u_2$ and choose $J',z$ as follows.
\begin{itemize}
\item If $u_{\ell-2}\in V(H)$, take $J':=(e,v,u_{\ell-1})$ and $z:=u_{\ell-2}$.
\item If $u_{\ell-2}\in X$, take $J':=(e,v,u_{\ell-1},u_{\ell-2})$
and $z:=u_{\ell-3}$.
\end{itemize}
In both cases the rim segment $W$ from $w$ to $z$ lies in $H-S$,
and $w,z$ are nonadjacent since $\ell\ge10$.
The inducedness of $C_v$ gives all required adjacencies and nonadjacencies
between $W$ and $J'$.
Let $E:=V(W)\cap K_h$. At most two vertices of the induced path $W$
can lie in the clique $K_h$, so the tuple is enumerated and $W$ certifies
a successful test.

For this tuple every vertex in $B$ belongs to $C_v$, even if the
shortest path found by the test differs from $W$.
As $V(C_v)\cap D=\{v\}$, $Q\subseteq D$ and $v\notin Q$, we have
$B\cap Q=\emptyset$. Hence some $y\in Y$ belongs to $\Gamma(w,z)$.
Every $a\in U$ sees both $w$ and $z$, so $T_a$ meets $T_w$ and $T_z$
and contains $\Gamma(w,z)$. This proves $U\subseteq R_y$.
Conversely, part~1 of \cref{lem:bridge} applied to $W$ gives an internal
vertex $u_i$ of $W$ in $K_y$. Here $3\le i\le\ell-3$ even when
$z=u_{\ell-2}$. Since $K_y$ is a clique,
$R_y\subseteq R(u_i)$, so $R_y\cap A\subseteq U$ and $v\notin R_y$.
Thus $R':=R_y$ supplies the required comparison.
\end{proof}

\subsection{Completing the list}\label{sec:finish}

We describe how to recover masks from the nested families of
\cref{sec:arms} and the rows in \cref{eq:fixedrows}.
At each successful leaf of \cref{sec:fixed}, start with $Z:=S\cup Q$.
Throughout the construction $Z$ records all vertices committed to deletion
for this bag, including any outside $K$.
Require $|Z|\le b$ and $Z\cap(P\cup(P_1\setminus S))=\emptyset$.

First process the nested families in a fixed order.
For each family $\mathcal F$, branch on replacing $Z$ by each distinct
legal union $Z\cup F$ with $F\in\mathcal F\cup\{\emptyset\}$.
The possible unions are nested, so for each increase in size there is
at most one child. Record only the newly added vertices as deletions.

Next let $I:=\emptyset$ record the vertices explicitly kept during the
following procedure. Group $R,R'\in\mathcal R$ together exactly when
$R\cap I=R'\cap I$. Choose the first $u\in K\setminus(Z\cup I)$ for which
two rows in one group differ on $u$.
Branch on adding $u$ to $Z$ if legal, or adding $u$ to $I$.
The latter branch splits at least one group. Protected vertices, including
those in $P_1\setminus S$, can be queried and have only the keep branch.
When no such $u$ exists output $Z\cap K$.
Remove duplicate outputs to obtain $\mathcal L_K$.
There are at most $b$ additions of single vertices to $Z$ in this procedure
and at most $|\mathcal R|$ additions to $I$, including the case
$\mathcal R=\emptyset$ when there are no queries.

We will need the guarantee on intermediate deletion choices as well as
the final mask.

\begin{lemma}\label{lem:coverage}
For every inclusion-minimal solution $D$ of $(G,P,b)$, the construction
of $\mathcal L_K$ has a branch whose deletion choices all lie in $D$
and whose final mask is $D\cap K$.
\end{lemma}
\begin{proof}
Use $S=D\cap P_1$ and follow a leaf of \cref{lem:fixed} with
$Q\subseteq D\setminus S$. This starts the union steps with $Z\subseteq D$.
In each $\mathcal F\cup\{\emptyset\}$ choose the largest member contained
in $D$. Nestedness ensures that this member contains every set in
$\mathcal F$ contained in $D$. The union is legal since $D$ avoids
$P\cup(P_1\setminus S)$ and has size at most $b$.

During the queries delete $u$ exactly when $u\in D$.
Thus $Z\subseteq D$ and $I\subseteq A$ throughout.
If a vertex $v\in(D\cap K)\setminus Z$ remains, no nested family
contains a set $F$ with $v\in F\subseteq D$.
By \cref{lem:fixed} two rows agree on $A$ and differ at $v$.
They still agree on $I$, and $v\notin I$, so $v$ is an available query.
Consequently termination implies $Z\cap K=D\cap K$.
\end{proof}

\section{Testing chordality across a boundary}\label{sec:join}

We need to decide which partial solutions can be combined across a bag
of $T$. We first give a criterion for gluing two chordal graphs and
bound the number of coordinates needed to express the criterion when
the boundary consists of a clique and at most $t$ more vertices.

\subsection{A forest for each minimal separator}

Let $B$ be a chordal graph, called the \emph{boundary}.
A \emph{side} of $B$ is a graph containing $B$ as an induced subgraph.
For two sides $L,R$ take disjoint copies of their vertices outside $B$
and identify equal vertices of $B$.
Let $L\oplus_B R$ be the graph with the union of the two edge sets.
In particular there are no edges between the two sets of \emph{private}
vertices $V(L)\setminus V(B)$ and $V(R)\setminus V(B)$.
Call $L,R$ \emph{compatible} if $L\oplus_B R$ is chordal.
If either side is nonchordal then compatibility is impossible.

For $S\subseteq V(B)$, a component $C$ of $B-S$ is \emph{full} if every
vertex of $S$ has a neighbor in $C$.
Let $\mathcal S(B)$ consist of all $S$ with at least two full components.
Equivalently, $S\in\mathcal S(B)$ if and only if $S$ is an inclusion-minimal
separator of some pair of vertices of $B$.
Indeed, restoring any one vertex of $S$ connects any two full components.
Conversely, for a pair minimally separated by $S$, restoring any vertex
of $S$ must connect the components of the pair, so both are full.
In particular $S$ is a clique by the two-path argument in \cref{lem:tree}.
The empty separator is allowed.

For each $S\in\mathcal S(B)$ call the full components of $B-S$
the \emph{ports} at $S$.
Define a bipartite graph $I_S(L,R)$ as follows.
One part consists of the ports at $S$.
The other part consists of the components of $L-V(B)$ and of $R-V(B)$.
Join a port $C$ to a private component $C'$ if an edge of $L\oplus_B R$
has one endpoint in $C$ and the other in $C'$.

We prove the form of W{\l}odarczyk's criterion that we will use for every
boundary in the algorithm.

\begin{lemma}[{\cite[Proposition~4.12]{w}}]\label{lem:glue}
For chordal sides $L,R$ of $B$, the graph $L\oplus_B R$ is chordal if
and only if $I_S(L,R)$ is a forest for every $S\in\mathcal S(B)$.
\end{lemma}
\begin{proof}
First suppose $L\oplus_B R$ is chordal.
Contracting an edge $uv$ of a chordal graph, discarding loops and merging
parallel edges, preserves chordality.
Indeed, a hole through the contracted vertex has two cycle neighbors
$a,b$. All internal vertices of the arc from $a$ to $b$ avoiding the
contracted vertex miss both $u$ and $v$.
If one endpoint of $uv$ sees both $a$ and $b$, replace the contracted
vertex by that endpoint. Otherwise, up to interchanging $u,v$, use the
path $a,u,v,b$.
Either replacement gives a hole before contraction, a contradiction.
A hole avoiding the contracted vertex would already have existed.

Delete $S$ and all nonfull components of $B-S$ from $L\oplus_B R$.
Contract each full component and each private component separately
to a vertex. The resulting graph is $I_S(L,R)$ and is chordal.
A shortest cycle in a bipartite graph is a hole, so $I_S(L,R)$ is a forest.

Conversely, suppose every $I_S(L,R)$ is a forest.
Let $F$ be obtained from $L\oplus_B R$ by contracting each private
component to a single vertex, leaving $B$ unchanged.
We prove first that $F$ is chordal, and then that expanding each contracted
component preserves chordality.

Suppose $F$ has a hole $C$.
Each side of $F$ is chordal by the contraction argument.
Hence $C$ uses private vertices of both sides.
Distinct private vertices of $F$ are nonadjacent, so the maximal
segments of $C$ in $B$ are nonempty paths.
Let $\mathcal W$ be the family of their vertex sets.
There are at least two members of $\mathcal W$, and no edge joins
distinct members since $C$ is induced.

Choose $S\subseteq V(B)\setminus\bigcup\mathcal W$ inclusion-minimal
subject to separating \emph{some} two members of $\mathcal W$ in $B-S$.
Deleting all of $V(B)\setminus\bigcup\mathcal W$ shows existence.
Every component $C'$ of $B-S$ meeting $\bigcup\mathcal W$ is full.
Indeed, some member of $\mathcal W$ lies outside $C'$, and the set of
neighbors of $C'$ in $S$ already separates $C'$ from that member.
A proper subset of $S$ with this property contradicts the choice of $S$.
Thus $S\in\mathcal S(B)$.

Replace each segment of $C$ in $B$ by the port containing the segment
and each private vertex of $C$ by its private component.
This gives a closed walk in $I_S(L,R)$ that visits at least two distinct
ports and uses each visited private component just once cyclically.
In a forest, both arcs of a closed walk between two distinct ports must
contain the unique path between the ports.
The path contains a private component, which would occur twice on the walk.
This contradiction proves chordality of $F$.

For the expansion step we use two properties of chordal graphs.
First, let $u$ be a vertex of a chordal graph $F'$ and let $C'$ be
a component of $F'-N_{F'}[u]$.
Every vertex outside $C'$ with a neighbor in $C'$ belongs to $N_{F'}(u)$.
These vertices form a clique, since otherwise a shortest path between two
nonadjacent ones through $C'$ would form a hole with $u$.
Second, gluing two chordal graphs along a clique preserves chordality.
A hole meeting both private parts would have to contain two nonconsecutive
vertices of the common clique to pass between the parts.

Expand one private vertex $u$ of $F$ to its original component.
All neighbors of $u$ lie in $B$. The graph on the expanded component
and $N_F(u)$ is an induced subgraph of $L$ or $R$, so is chordal.
Each component outside $N_F[u]$ has the same neighbors outside the
component as before expansion, and these neighbors form a clique by the
first property. Add each such component together with its neighbors
along that clique. Each graph added is induced in $F$, so the second
property proves chordality after expansion.
No private component has edges to any other private component.
Thus the same argument applies at each expansion, with the current
chordal graph in place of $F$, until we recover $L\oplus_B R$.
\end{proof}

We now encode each chordal side $L$ separately.
For every $S\in\mathcal S(B)$ and every private component of $L$ touching
at least one port, choose its first neighboring port $C$.
Add one edge from $C$ to each other neighboring port.
Use a separate copy of the port set for each $S$, and keep edge occurrences
distinct even if their endpoints agree.
Let $F_B(L)$ be the resulting multigraph on all ports, including
isolated ports.

For each $S$, this construction contracts one edge at each nonisolated
private component in $I_S(L,R)$ and discards isolated private components.
Here we retain parallel edges, regarding a pair of them as a cycle.
Each contraction removes one edge and one vertex without changing the
number of connected components, and no contracted edge is a loop.
Thus the equality between the number of edges and the number of vertices
minus the number of components is preserved.
This equality characterizes forests, by taking a spanning tree in each
component. Hence \cref{lem:glue} gives
\begin{equation}\label{eq:compatibility}
 L\oplus_B R\text{ is chordal}
 \quad\Longleftrightarrow\quad
 F_B(L)\uplus F_B(R)\text{ is a forest},
\end{equation}
where $\uplus$ combines edge occurrences on the same port set.
Taking $R=B$ shows that $F_B(L)$ itself is a forest.

\subsection{Bounding the number of independent edges}

For $S\in\mathcal S(B)$ let $f_S$ be the number of ports at $S$.
Define $r:=\sum_{S\in\mathcal S(B)}(f_S-1)$.
Every forest $F_B(L)$ has at most $r$ edges, since edges join ports
of the same separator.
We bound $r$ in terms of the number of vertices of $B$ outside one clique.

\begin{lemma}\label{lem:dimension}
If $C$ is a clique of $B$ and $|V(B)\setminus C|\le t$, then $r\le t$.
All separators in $\mathcal S(B)$ and their ports can be computed in
polynomial time.
\end{lemma}
\begin{proof}
For empty $B$ we have $\mathcal S(B)=\emptyset$.
Otherwise take a clique tree $T^B$ of $B$ by \cref{lem:tree} and let
$q:=|V(T^B)|$.
We show that precisely $f_S-1$ edges of $T^B$ have endpoint bags
intersecting in $S$ for each $S\in\mathcal S(B)$.

Fix $S\in\mathcal S(B)$.
The bags containing $S$ induce a nonempty subtree since $S$ is a clique
and the intersection of subtrees in a tree is connected when nonempty.
For any full component $C'$ of $B-S$, the union of the occurrence
subtrees of vertices in $C'$ is connected, since $C'$ is connected.
This union meets the occurrence subtree of every $s\in S$ by fullness.
The occurrence subtrees for $s\in S$ meet pairwise.
Pairwise intersecting subtrees of a tree have a common node.
Indeed, root the tree arbitrarily and take a deepest top among the subtrees.
For each other subtree, the path from its top to an intersection with the
chosen subtree passes through the chosen top.
Consequently some bag contains $S$ and a vertex of $C'$.
The set of all such bags is connected by intersection of the two connected
node sets.

In particular $S$ is not a maximal clique.
Every bag containing $S$ has vertices outside $S$, and these lie in one
full component since the bag is a clique.
The subtree for $S$ therefore splits into $f_S$ nonempty connected parts.
An edge between parts has intersection exactly $S$.
For the converse, removing any edge of $T^B$ separates the vertices
outside the intersection of its endpoint bags into the two sides of
the edge. Indeed each such vertex occurs on only one side, and every
edge of $B$ is contained in a bag.
Each endpoint bag has a vertex outside the intersection by maximality,
and the two vertices lie in different full components for the intersection.
Thus every tree edge has intersection in $\mathcal S(B)$ and runs
between different parts for that separator.

Contracting the $f_S$ parts gives a tree on $f_S$ nodes, so there are
$f_S-1$ edges with intersection $S$.
Summing over $S$ gives $r=q-1$.
Root $T^B$ at a bag containing $C$.
From each nonroot bag choose one vertex absent from its parent.
The chosen bag is the highest occurrence of its chosen vertex, so the
$q-1$ vertices are distinct and outside $C$. Hence $r\le t$.
Enumerating the tree edge intersections without repetition and testing
components of $B-S$ for fullness gives the claimed algorithm.
\end{proof}

\subsection{Representing compatibility over the binary field}\label{sec:binary}

We give a vector for each chordal side whose scalar product with a second
vector tests \cref{eq:compatibility}.
Choose one port per separator as a \emph{ground}.
For each ground $i$ let $e_i:=0$, and give the other ports distinct
standard unit vectors $e_i$ in $\F_2^r$.
All choices of coordinates depend only on $B$.
For a multigraph $F$ on the ports with edges within separators let
$U_F$ be the span over $\F_2$ of the columns $e_i+e_j$ for $ij\in E(F)$.
Let $v_F\in\F_2^{2^r}$ be the membership vector of $U_F$, indexed by
the elements of $\F_2^r$.

The next lemma permits us to keep a basis of actual partial solutions.

\begin{lemma}\label{lem:binary}
For chordal sides $L,R$ of $B$, let $F:=F_B(L)$ and $F':=F_B(R)$.
Then $v_F^{\mathsf T}v_{F'}=1$ over $\F_2$ exactly when $L,R$ are compatible.
\end{lemma}
\begin{proof}
The columns of a cycle sum to zero, including a pair of parallel edges.
Conversely, any nonempty subset of edges of a forest has a nontrivial
tree component. At most one vertex of that component is grounded, and
at least two vertices are leaves.
The coordinate of an ungrounded leaf occurs exactly once in the sum of
the selected columns, so the sum is nonzero.
Thus the columns are independent exactly for forests.

Since $F$ and $F'$ are forests individually, the combined columns are
independent if and only if $U_F\cap U_{F'}=\{0\}$.
Indeed a dependence must use columns of both forests and gives a nonzero
vector represented on both sides. Conversely two expressions for a
common nonzero vector give a dependence.
The scalar product counts $|U_F\cap U_{F'}|$ modulo two.
This cardinality equals $2^{\dim(U_F\cap U_{F'})}$, which is odd precisely
for a trivial intersection. Apply \cref{eq:compatibility}.
\end{proof}

\section{Combining the lists by dynamic programming}\label{sec:dp}

Given lists on the bags of $T$, we find a smallest solution of $(G,P,b)$
whose restrictions belong to the lists, or report that none exists.
For this section the lists may be arbitrary, since later we will also
use lists obtained by stopping some branches early.

\subsection{The families represented by the tables}\label{sec:tables}

After constructing the lists, root $T$ at any one node $o$ for the
entire dynamic program.
For each node $i$ let $d_i$ be the number of children of $i$ and order
them as $c_1,\ldots,c_{d_i}$ locally at $i$.
For $0\le j\le d_i$ let $T[i,j]$ consist of $i$ and all nodes of the
subtrees rooted at $c_1,\ldots,c_j$.
Define $V[i,j]:=X\cup\bigcup_{a\in T[i,j]}K_a$.
For $D\subseteq V[i,j]$ let $L[i,j,D]:=G[V[i,j]\setminus D]$.

For each $M_i\in\mathcal L_{K_i}$ and $0\le s\le b$ define the family
\begin{align*}
 \mathcal D[i,j,M_i,s]:=\{D\subseteq V[i,j]\setminus P:\ &
  |D|=s,\quad D\cap K_i=M_i,\quad L[i,j,D]\text{ is chordal},\\
 &D\cap K_a\in\mathcal L_{K_a}\text{ for every }a\in T[i,j]\}.
\end{align*}
The common boundary of the surviving graphs in this family is
$B_i(M_i):=G[X\cup(K_i\setminus M_i)]$.
If $B_i(M_i)$ is nonchordal, the family is empty.
At the root $V[o,d_o]=V(G)$, so we seek the smallest $s$ for which a
family $\mathcal D[o,d_o,M_o,s]$ is nonempty, and one of its members.
At a prescribed size $s$ the number of solutions respecting the lists is
$\sum_{M_o\in\mathcal L_{K_o}}|\mathcal D[o,d_o,M_o,s]|$, since distinct
root masks specify disjoint families.

We first describe the recurrence for the full families.
For $j=0$, the only possible member is $M_i$, which belongs exactly when
$s=|M_i|$ and $B_i(M_i)$ is chordal.
For $j\ge1$ let $c:=c_j$ and $I:=K_i\cap K_c$.
For each $J\subseteq I$ occurring as a child mask restriction and each
$0\le s_2\le b$, pool the child families into
\begin{equation}\label{eq:pool}
 \mathcal P[c,J,s_2]:=
 \biguplus_{\substack{M_c\in\mathcal L_{K_c}\\M_c\cap I=J}}
 \mathcal D[c,d_c,M_c,s_2].
\end{equation}
Treat missing entries as empty. The boundary for the pooled family is
$B_I(J):=G[X\cup(I\setminus J)]$.
For the parent mask $M_i$ let $J:=M_i\cap I$.
Form the pairs
\begin{equation}\label{eq:pairs}
 D_1\in\mathcal D[i,j-1,M_i,s_1],\qquad
 D_2\in\mathcal P[c,J,s_2],\qquad
 s_1+s_2-|J|=s .
\end{equation}
Keep $D_1\cup D_2$ exactly when $L[i,j,D_1\cup D_2]$ is chordal.
The order of evaluation is from children to parents and by increasing
$j$ at each node.

We verify the recurrence, including uniqueness for the counting algorithm.

\begin{lemma}\label{lem:recurrence}
The retained pairs in \cref{eq:pairs} are in bijection with
$\mathcal D[i,j,M_i,s]$ by union.
The surviving graph of a pair is
$L[i,j-1,D_1]\oplus_{B_I(J)}L[c,d_c,D_2]$.
\end{lemma}
\begin{proof}
Removing the edge $ic$ of $T$ separates the subtree at $c$ from
$T[i,j-1]$. Any host vertex occurring on both sides occurs at $i$ and
$c$ by connectedness. Thus
$V[i,j-1]\cap V[c,d_c]=X\cup I$.
A host vertex in $V[i,j-1]\setminus I$ has no occurrence in the subtree
at $c$, and a host vertex in $V[c,d_c]\setminus I$ has no occurrence
outside that subtree. Such vertices cannot share a bag, so no host
edge joins the two private parts.
Both sets in \cref{eq:pairs} avoid $X$ and
delete exactly $J$ from $I$. Hence $D_1\cap D_2=J$, and the claimed
gluing gives precisely $L[i,j,D_1\cup D_2]$.

For every retained pair the union has size $s$, avoids $P$ and restricts
to $D_1,D_2$ on the two vertex sets. Therefore the union satisfies every
bag constraint and belongs to $\mathcal D[i,j,M_i,s]$.
Conversely, restrict any member $D$ of $\mathcal D[i,j,M_i,s]$ to
$V[i,j-1]$ and $V[c,d_c]$.
Both restrictions leave chordal induced subgraphs of $L[i,j,D]$.
The restrictions satisfy \cref{eq:pairs} with their own cardinalities
and determine the child mask $D\cap K_c$ uniquely.
Thus restriction is inverse to union.
\end{proof}

\subsection{Reducing the families}\label{sec:reduce}

We describe the invariant that permits replacing a family by a small
subset of its members.
Fix an entry of $\mathcal D$ or $\mathcal P$, let $\mathcal A$ be its
family, $B$ its boundary, and $L_D$ the surviving graph for $D\in\mathcal A$.
An \emph{exterior} is any side $R$ of $B$ using fresh vertices outside $B$.
For optimization the stored family $\mathcal A'\subseteq\mathcal A$ must
satisfy, for every exterior $R$,
\begin{equation}\label{eq:optinv}
 \exists D\in\mathcal A:\ L_D\oplus_B R\text{ is chordal}
 \quad\Longleftrightarrow\quad
 \exists D\in\mathcal A':\ L_D\oplus_B R\text{ is chordal}.
\end{equation}
All members of an entry have the same cost.
For counting over a prime field $\F_p$, assign coefficients
$\alpha_D\in\F_p$ to the stored members.
For any graphs $L,R$ sharing boundary $B$, let $\chi_B(L,R)$ equal one
if $L\oplus_B R$ is chordal and zero otherwise.
The counting invariant is
\begin{equation}\label{eq:countinv}
 \sum_{D\in\mathcal A}\chi_B(L_D,R)
 =
 \sum_{D\in\mathcal A'}\bigl(\alpha_D\cdot\chi_B(L_D,R)\bigr)
 \quad\text{in }\F_p .
\end{equation}
At the root, taking $R=B$ tests nonemptiness in \cref{eq:optinv}
and returns $|\mathcal A|$ modulo $p$ in \cref{eq:countinv}.

We use a common reduction rule.
Suppose that at a fixed boundary $B$ each chordal side $L$ has a vector
$v(L)$ over a field and, for each chordal exterior $R$, some linear
functional $\varphi_R$ satisfies
$\varphi_R(v(L))=\chi_B(L,R)$.
For a nonchordal exterior take the zero functional.
Keep members whose vectors form a basis of the span of the input vectors.
For counting, express every input vector in this basis and distribute
its coefficient to the basis members according to the expression.

The next lemma verifies the rule for either invariant.

\begin{lemma}\label{lem:basis}
Basis reduction preserves \cref{eq:optinv}.
Over $\F_p$ the coefficient distribution also preserves \cref{eq:countinv}.
\end{lemma}
\begin{proof}
Let $\mathcal C$ be the family before reduction and $\mathcal C'$ the
basis subfamily. Write
$v(L_D)=\sum_{E\in\mathcal C'}(\gamma_{D,E}\cdot v(L_E))$
for every $D\in\mathcal C$.
If $\chi_B(L_D,R)=1$, applying $\varphi_R$ shows that some
$E\in\mathcal C'$ has $\chi_B(L_E,R)=1$.
Conversely, $\mathcal C'\subseteq\mathcal C$.
This proves preservation of \cref{eq:optinv}.

For counting, set
$\alpha'_E:=\sum_{D\in\mathcal C}(\alpha_D\cdot\gamma_{D,E})$.
Then
\begin{align*}
 \sum_{D\in\mathcal C}\bigl(\alpha_D\cdot\chi_B(L_D,R)\bigr)
 &=\sum_{D\in\mathcal C}\sum_{E\in\mathcal C'}
   \bigl(\alpha_D\cdot\gamma_{D,E}\cdot\chi_B(L_E,R)\bigr)\\
 &=\sum_{E\in\mathcal C'}\bigl(\alpha'_E\cdot\chi_B(L_E,R)\bigr).
\end{align*}
The first equality applies $\varphi_R$ to the basis expressions.
The second exchanges the finite sums and collects the coefficients of
each $E$. This proves preservation of \cref{eq:countinv}.
\end{proof}

Let $\mathsf D[i,j,M_i,s]$ and $\mathsf P[c,J,s_2]$ denote the stored
entries representing $\mathcal D[i,j,M_i,s]$ and $\mathcal P[c,J,s_2]$,
respectively. Use the base cases and transitions in \cref{sec:tables}
on stored members and apply basis reduction to each newly formed entry.
In \cref{eq:pool} recompute the vectors at $B_I(J)$.
In \cref{eq:pairs} test chordality on the union and compute the vectors
of retained unions at $B_i(M_i)$.
For counting, start all base members with coefficient one, carry
coefficients unchanged into the pool, and give each retained pair the
product of its coefficients.

Basis reduction concerns a fixed boundary. We next prove that a change
of boundary during a transition preserves the same guarantees.

\begin{lemma}\label{lem:transitions}
If the vectors and functionals exist at every chordal boundary, the stored
entries satisfy \cref{eq:optinv} for optimization and
\cref{eq:countinv} for counting, respectively.
\end{lemma}
\begin{proof}
Induct in the order of evaluation.
The base entries contain their entire families before reduction.
By \cref{lem:basis} it suffices to check the two transitions before
reducing their outputs.

\emph{Pooling.}
Fix $c,J,s_2$ in \cref{eq:pool} and an exterior $R$ at $B_I(J)$.
For each child mask $M_c$ with $M_c\cap I=J$, define
$R_c:=B_c(M_c)\oplus_{B_I(J)}R$.
The graph $R_c$ adds the surviving vertices of $K_c\setminus I$ to
$R$ with their edges in $B_c(M_c)$ and no edges to private vertices of $R$.
For every $D_2\in\mathcal D[c,d_c,M_c,s_2]$ we have
\[
 L[c,d_c,D_2]\oplus_{B_c(M_c)}R_c
 = L[c,d_c,D_2]\oplus_{B_I(J)}R
\]
up to the names of private vertices.
Indeed, $B_c(M_c)$ is already induced in $L[c,d_c,D_2]$.
The induction hypothesis for each child mask against $R_c$ therefore
applies to that mask's contribution against $R$.
Taking the disjunction for optimization or the sum for counting over
the disjoint families in \cref{eq:pool} proves the required invariant.

\emph{Combining a pair.}
Fix $M_i,J,s_1,s_2$ as in \cref{eq:pairs} and an exterior $R$ at
$B_i(M_i)$. For fixed $D_1$, the graph
$L[i,j-1,D_1]\oplus_{B_i(M_i)}R$ is an exterior at $B_I(J)$
for the child. Conversely, for fixed $D_2$, the graph
$L[c,d_c,D_2]\oplus_{B_I(J)}R$ is an exterior at $B_i(M_i)$ for the
parent, since $R$ contains $B_i(M_i)$ as an induced subgraph.
Both gluings give the union in \cref{lem:recurrence} with $R$ attached.
Indeed, the child shares precisely $V(B_I(J))$ with each of the other
two graphs. The absence of any further edges between the two private
parts follows from \cref{lem:recurrence} and the definition of gluing.

For optimization, start with any pair accepted by $R$.
Apply \cref{eq:optinv} first to replace $D_2$ while fixing $D_1$,
then to replace $D_1$ while fixing the stored replacement for $D_2$.
Both replacements preserve the sizes and $J$, and the new pair is still
accepted. The converse follows because only actual members are stored.

For counting, let $a(D_1,D_2)$ denote the compatibility value of the
union against $R$. Abbreviate the two full families in \cref{eq:pairs}
by $\mathcal A_1,\mathcal A_2$ and their stored subfamilies by
$\mathcal A'_1,\mathcal A'_2$.
Then
\begin{align*}
 \sum_{D_1\in\mathcal A_1}\sum_{D_2\in\mathcal A_2} a(D_1,D_2)
 &=\sum_{D_1\in\mathcal A_1}\sum_{D_2\in\mathcal A'_2}
      \bigl(\alpha_{D_2}\cdot a(D_1,D_2)\bigr)\\
 &=\sum_{D_2\in\mathcal A'_2}\biggl(\alpha_{D_2}\cdot
         \sum_{D_1\in\mathcal A_1}a(D_1,D_2)\biggr)\\
 &=\sum_{D_2\in\mathcal A'_2}\sum_{D_1\in\mathcal A'_1}
    \bigl(\alpha_{D_2}\cdot\alpha_{D_1}\cdot a(D_1,D_2)\bigr).
\end{align*}
The first and third equalities use \cref{eq:countinv} at the child and
parent boundaries, respectively. The second exchanges the two sums.
These applications also hold when an exterior is nonchordal, since
then every compatibility value for that exterior vanishes.

A nonchordal union has compatibility value zero against every $R$,
so discarding such unions is valid for both invariants.
Finally, \cref{lem:recurrence} allows us to combine the contributions for
all $s_1,s_2$ satisfying $s_1+s_2-|J|=s$ without multiplicities.
\end{proof}

\subsection{Cost of combining the lists}

We bound the optimization time in terms of the sum
$N:=\sum_{i\in V(T)}|\mathcal L_{K_i}|$.
If any list is empty, report failure immediately.
The next lemma bounds the work for nonempty lists.

\begin{lemma}\label{lem:opt}
A minimum solution respecting all the lists can be found, or its absence
certified, in time $N16^t\poly$.
\end{lemma}
\begin{proof}
Every boundary used in \cref{sec:tables} consists of a clique of surviving
host vertices and $X$. By \cref{lem:dimension,lem:binary} the vector
$v_{F_B(L)}$ has length at most $2^t$ and the required functional is
the scalar product with $v_{F_B(R)}$.
The root test in \cref{sec:reduce} and \cref{lem:transitions} give
correctness, with an actual stored set as witness.

Compute $F_B(L)$ by component and adjacency tests for the separators of
\cref{lem:dimension}. Each of the $2^r$ vector coordinates requires just
a span membership test on at most $r$ columns of length $r$.
Thus a vector takes $2^t\poly$ time to construct.
Insertion into a binary basis costs at most $4^t\poly$ time by eliminating
against at most $2^t$ rows of length at most $2^t$.

Each stored entry contains at most $2^t$ members.
Pooling scans each child mask once per size and inserts its members
into the group indexed by $J=M_c\cap I$.
For a parent mask $M_i$ only the group $J=M_i\cap I$ is needed.
For fixed sizes the number of pairs per parent mask per child is
therefore at most $4^t$. Each pair costs $4^t\poly$ time including
the chordality test and basis insertion.
One can group and find masks by their incidence vectors using a binary
trie of depth at most $n$. The numbers of sizes, tree nodes and children
are polynomial in $n$. Summing the child and parent costs separately
gives $N16^t\poly$.
\end{proof}

\section{Running time for optimization}\label{sec:runtime}

We prove the $80^k\poly$ bound in \cref{thm:main}.
First we analyze the algorithm using complete lists.
Then we stop some branches of the list construction and solve smaller
instances of the original problem on those branches.

\subsection{The weight of a list search}

We count search nodes by the number of distinct vertices committed to
deletion. For now fix a leaf $(G,P,b)$ of \cref{sec:compress} and one
bag $K$.
The search for the first cover in \cref{lem:arms} costs $4^{2b+t}\poly$
and is accounted for separately.
After this search, a branch first chooses $S\subseteq P_1$, then
selects $Q,Y$ in \cref{sec:fixed}, and finally takes unions and queries
vertices in \cref{sec:finish}.
Let $d$ be the number of vertices committed to deletion so far on the
branch. Thus $d$ increases on choosing a vertex of $S$ or $Q$, on adding
new vertices by a union, and on answering a query by deleting a vertex.
Marks and decisions to keep vertices do not increase $d$.

Fix $0<x<1/4$ and give each node weight $x^d$.
Let $c_x:=(1-x)^{-1}$, and define
\begin{equation}\label{eq:weights}
 \beta(x):=c_x^2,\qquad
 \eta(x):=c_x^2\left(\frac{x}{c_x}+\frac{c_x}{1-4x}\right).
\end{equation}
The next bound includes nodes of unsuccessful branches and nodes at
which only some choices have been made.

\begin{lemma}\label{lem:weight}
The sum of the node weights for one bag after finding the cover in
\cref{lem:arms} is at most $\eta(x)^b\beta(x)^t\poly$.
The same bound holds if, at any union step, some children are omitted
or replaced by terminal children, provided that there is still at most
one child per increase in $d$.
\end{lemma}
\begin{proof}
A partial sequence of choices specifies one search node because the
order of requirements, families and queries is fixed.
We bound the total weight by encoding these sequences in four stages.

\emph{Choices in $P_1$.}
For $p$ deletions from $P_1$ there are at most $\binom bp$ completed
choices, each of weight $x^p$.
An unfinished choice is encoded by padding the unprocessed vertices
with keep decisions and recording the position at which the choice
stopped. This costs a factor at most $b+1$.
Let $a_0:=b-p$.

\emph{Selection of $Q$ and $Y$.}
With $m$ marks and $j$ selections the sequence is specified by the
positions of the $j$ selections and one of at most four indices for each.
Indeed, the next requirement determines the sole mark option and its
offered vertices. For each $0\le m\le a_0$, distributing selections
among the $m+1$ gaps around the marks gives
\[
 \sum_{j\ge0}\left(\binom{j+m}{j}\cdot(4x)^j\right)
 =\left(\sum_{j\ge0}(4x)^j\right)^{m+1}
 =(1-4x)^{-m-1}.
\]
The series overcounts the branches by dropping the restriction on $j$.
The total factor for all $m$ is at most
$(a_0+1)(1-4x)^{-a_0-1}$.

\emph{Unions.}
For any fixed state the increase in $d$ determines the child uniquely,
so each family contributes a factor at most $\sum_{j\ge0}x^j=c_x$.
There are at most $b+t$ families. For a partial sequence record the
length and pad with zeros, for a bound of $(b+t+1)c_x^{b+t}$.

\emph{Queries.}
By \cref{eq:fixedrows} the number of keep decisions is at most
$t+a_0+m\le t+2a_0$.
For exactly $i$ keep decisions a sequence of answers is specified by the
numbers of deletions in the $i+1$ gaps. This gives a factor at most
$c_x^{i+1}$ and at most $(t+2a_0+1)c_x^{t+2a_0+1}$ in total.

For a node inside one stage, record the stage and use the same bounds
on its prefix. Each subsequent stage may be omitted, since every
continuation bound is at least one.
All length factors are polynomial in $n$ as $b,t\le n$.
Extracting the constant factors $c_x$ and $(1-4x)^{-1}$ leaves the
following sum multiplied by $\poly$,
\begin{align*}
 &\sum_{p=0}^b\left(\binom bp\cdot x^p\cdot(1-4x)^{-(b-p)}
          \cdot c_x^{b+t}\cdot c_x^{t+2(b-p)}\right)\\
 &\qquad =c_x^{2b+2t}\sum_{p=0}^b\left(\binom bp\cdot
      (x/c_x)^p\cdot\left(\frac{c_x}{1-4x}\right)^{b-p}\right)\\
 &\qquad =c_x^{2b+2t}\left(\frac{x}{c_x}+\frac{c_x}{1-4x}\right)^b
 =\eta(x)^b\beta(x)^t .
\end{align*}
The first equality collects the powers of $c_x$, the second uses the
binomial theorem, and the third uses \cref{eq:weights}.
The estimate for unions uses only the fact that each increase determines
at most one child. Hence the estimate applies also to the shortened
searches in the lemma.
\end{proof}

\subsection{Accounting for the choices outside a bag}\label{sec:outer}

We now count the work over all input prefixes, choices in $M$, short
holes and bags. Fix $x:=1/29$, so that $9x<1<\eta(x)$.
For $\lambda\in\{1,16\}$ define
$w_\lambda:=x+\lambda\eta(x)\beta(x)$.
Include in $d$ the deletions on the way to the leaf of \cref{sec:compress}.
The value $\lambda=1$ will count search nodes, while $\lambda=16$
will additionally account for the time in \cref{lem:opt}.

\begin{lemma}\label{lem:outer}
The searches for one arm cover per bag take total time at most $65^k\poly$.
Excluding those searches, the sum of $x^d$ over all branching nodes,
with an extra factor $\lambda^t$ on the nodes inside each list
construction, is at most $w_\lambda^k\poly$.
These bounds also hold when branches stop early as in \cref{lem:weight}.
\end{lemma}
\begin{proof}
Consider one input prefix. If $j$ vertices of $M$ have been deleted
and $h$ short holes have been processed, then $t\le k+1-j$
and $b=k-j-h$. There are at most $\binom{k+1}{j}$ choices for the deleted
part of $M$ and at most $9^h$ branches at depth $h$ in step~2 of
\cref{sec:compress}. There are at most $n$ bags at each leaf.
By \cref{lem:arms}, the exponential contribution of the arm searches
is bounded by
\begin{align*}
 &\sum_{j=0}^k\left(\binom{k+1}{j}\cdot4^{k+1-j}\cdot
       \sum_{h=0}^{k-j}\bigl(9^h\cdot16^{k-j-h}\bigr)\right)\\
 &\qquad\le \frac{1}{16(1-9/16)}
      \sum_{j=0}^{k+1}\left(\binom{k+1}{j}\cdot64^{k+1-j}\right)
 =\frac{65^{k+1}}{16(1-9/16)} .
\end{align*}
The inequality sums the geometric series of ratio $9/16$ and includes
one extra nonnegative term at $j=k+1$.

By \cref{lem:weight}, the weighted contribution of the list constructions
is bounded by $\poly$ times
\begin{align*}
 &\sum_{j=0}^k\left(\binom{k+1}{j}\cdot x^j\cdot
   (\lambda\beta(x))^{k+1-j}\cdot
   \sum_{h=0}^{k-j}\bigl((9x)^h\cdot\eta(x)^{k-j-h}\bigr)\right)\\
 &\qquad\le\frac{1}{\eta(x)-9x}
   \sum_{j=0}^{k+1}\left(\binom{k+1}{j}\cdot x^j\cdot
      (\lambda\beta(x)\eta(x))^{k+1-j}\right)
 =\frac{w_\lambda^{k+1}}{\eta(x)-9x}.
\end{align*}
Here $x^{j+h}$ accounts for the $j$ deletions from $M$ and the $h$
deletions on short holes.
The inequality sums a geometric series of ratio $9x/\eta(x)$.
Internal short-hole nodes are covered by the same estimate because
$\eta(x),\lambda\beta(x)\ge1$.
For partial choices in $M$, pad the unread part with keep decisions
and record the position, at a factor at most $k+2$.
Finally there are $n$ input prefixes, which contributes only a polynomial
factor. Stopping early respects all the estimates by \cref{lem:weight}.
\end{proof}

Every node of the complete search has $d\le k$, hence $x^d\ge x^k$.
With $\lambda=16$ the weight of a completed list branch includes the
factor $16^t$ needed in \cref{lem:opt}. During generation insert each mask into a binary trie for its bag,
as in \cref{lem:opt}. This removes duplicates in polynomial time per
output and can only decrease the number of masks to be combined.
It follows from \cref{lem:outer} that the complete algorithm takes time
$c_0^k\poly$ for $c_0:=\max\{65,w_{16}/x\}$.
By \cref{lem:partition,lem:coverage,lem:opt} the algorithm returns a
minimum solution if one exists.

\subsection{Stopping after a fixed number of deletions}\label{sec:stop}

We now reduce the base $c_0$ by using smaller instances of \chvd{}.
Suppose an algorithm $\mathcal A$ already solves the optimization problem
in \cref{thm:main} in time $c^k\poly$, for a constant $c\ge1$.
Define $\theta:=13/35$ and $s:=\lceil\theta k\rceil$.
For $k>0$ we have $1\le s\le k$.

Use the prefix procedure of \cref{sec:compress}.
On the current prefix $F_i$, follow each branch only until the number
of committed deletions reaches $s$. For a branch inside the list search
at $K$, these deletions are $Z_0\cup Z$ in the notation of
\cref{sec:compress,sec:finish}. While choosing $S$ and $Q$, let $Z$
consist of the vertices selected for these two sets so far.
Start a separate search for each bag,
always starting with the same $Z_0$ at the given leaf.
In particular the choices for one bag are never charged to another bag.
Selections in the first cover of \cref{lem:arms} are only candidates in
$P_1$ and do not count towards $s$.

At a union step, several choices may cross the threshold.
Let $d<s$ be the number already committed. Keep every legal child adding
fewer than $s-d$ vertices.
Among legal children adding at least $s-d$ vertices, take the smallest
union by inclusion, if one exists.
Create just one more child, committing to the first $s-d$ new vertices
of that union, and stop there.
The new vertices are contained in every legal union crossing the
threshold, by nestedness.
At every other step at most one deletion is made.

On stopping with the set $Z_*$ of $s$ committed vertices, run $\mathcal A$
on $F_i-Z_*$ with budget $k-s$ and only the original protections on
$V(F_i)\setminus Z_*$.
For each success adjoin $Z_*$ to the returned solution.
For each leaf of \cref{sec:compress} reached without stopping, also apply
\cref{lem:opt} using only masks from branches completed below $s$,
adjoining $Z_0$ to any solution found.
For an empty host use the empty residual set as in \cref{sec:compress}.
Take a smallest solution obtained for $F_i$, reporting infeasibility
if no branch succeeds.

We show that the restricted lists suffice whenever the calls to
$\mathcal A$ fail to find a minimum solution.

\begin{lemma}\label{lem:stop}
The procedure of \cref{sec:stop} solves the optimization problem of
\cref{thm:main}. Its running time is at most $\tau(c)^k\poly$, where
\begin{equation}\label{eq:base}
 \tau(c):=\max\{65,\ x^{-\theta}w_{16},\
                       x^{-\theta}w_1 c^{1-\theta}\}.
\end{equation}
\end{lemma}
\begin{proof}
Every committed vertex is originally unprotected.
A solution on $F_i-Z_*$ of size at most $k-s$ therefore extends to a
solution on $F_i$ by adding $Z_*$, even if the solution violates some
temporary protection. The solutions from completed lists extend by
\cref{lem:partition}.

Conversely, let $D_0$ be a minimum solution on $F_i$.
Follow its branch from \cref{lem:partition}.
If the branch stops during the choices in $M$ or on a short hole,
then $Z_*\subseteq D_0$.
Otherwise $D:=D_0\setminus Z_0$ is minimum at the leaf.
If the host is empty the empty residual solution suffices.
For every bag $K$, take one branch from \cref{lem:coverage} for $D$.
If any such branch stops, then again $Z_*\subseteq D_0$, including when
a union is shortened, since all $s-d$ chosen vertices belong to the union
on the branch for $D$.
In either stopping case $D_0\setminus Z_*$ is feasible for the call to
$\mathcal A$, so lifting a minimum solution costs at most $|D_0|$.
If none stops, all masks $D\cap K$ are listed.
Although the auxiliary choices for different bags need not agree,
$D$ itself satisfies every mask constraint. Hence \cref{lem:opt}
recovers a residual solution of size at most $|D|$.
Induction on the prefix index now proves correctness.

For the time bound, every stopped branch has weight $x^s$ and all
visited nodes have weight at least $x^s$.
By \cref{lem:outer} with $\lambda=1$, there are at most
$x^{-s}w_1^k\poly$ calls to $\mathcal A$.
Each call costs at most $c^{k-s}\poly$.
Using $\lambda=16$ for the remaining work pays for every completed
mask and every internal node, so the time outside the calls is at most
$(65^k+x^{-s}w_{16}^k)\poly$.
In particular the factor $16^t$ does not multiply the number of calls
to $\mathcal A$.
Since $x^{-s}\le x^{-1}(x^{-\theta})^k$ and $k-s\le(1-\theta)k$,
the sum satisfies \cref{eq:base}.
\end{proof}

We finally bound the number of applications of \cref{lem:stop} needed
to reduce the base to $80$.

\begin{lemma}\label{lem:time}
Sixteen applications of \cref{lem:stop} to the complete
algorithm give a deterministic optimization algorithm with running
time $80^k\poly$.
\end{lemma}
\begin{proof}
At $x=1/29$, substitution in \cref{eq:weights} and
$w_\lambda=x+\lambda\eta(x)\beta(x)$ gives
\[
 w_1=\frac{18158159909}{12477516800},\qquad
 w_{16}=\frac{17754791909}{779844800}.
\]
Put $c_*:=797/10$. Direct integer comparisons give
$29^{13}w_1^{35}<c_*^{13}$ and $29^{13}w_{16}^{35}<c_*^{35}$.
Hence $x^{-\theta}w_1\le c_*^\theta$ and $x^{-\theta}w_{16}\le c_*$.

Define $c_{i+1}:=\tau(c_i)$ starting from $c_0$ in \cref{sec:outer}.
By \cref{eq:base},
\[
 \frac{c_{i+1}}{c_*}
 \le\max\left\{1,\left(\frac{c_i}{c_*}\right)^{1-\theta}\right\}.
\]
Since $c_0<10c_*$, induction gives $c_i/c_*\le10^{(22/35)^i}$.
In particular $(22/35)^{16}<1/1000$ and
\[
 \left(\frac{80}{c_*}\right)^{1000}
 =\left(1+\frac{3}{797}\right)^{1000}
 \ge 1+1000\cdot\frac{3}{797}+
 \binom{1000}{2}\left(\frac{3}{797}\right)^2>10 .
\]
Thus $c_{16}<80$. Sixteen applications of \cref{lem:stop} increase
the polynomial degree by at most an absolute constant.
\end{proof}

\section{Counting minimum deletion sets}\label{sec:count}

For counting we run the algorithm with complete lists.
The binary representation of \cref{lem:binary} suffices to compute
the parity of the answer. To recover the answer itself we give a
representation valid over every prime field.

\subsection{A determinant formula for forests}

Use the grounds and coordinates from \cref{sec:binary}, now over the
integers. Let $F$ be a loopless multigraph on the ports, with edges
only between ports of the same separator.
Orient its edges arbitrarily and order them.
For $J\subseteq E(F)$ define an $r$-row matrix $M(F,J)$ by giving each
edge $ij$ outside $J$ the column $e_i-e_j$ and each edge $ij$ in $J$
the two columns $e_i,e_j$ in that order.
Parallel edges are separate elements of $E(F)$.
For $I\subseteq[r]:=\{1,\ldots,r\}$ let $U_I$ consist of the columns
of the identity matrix indexed by $I$, in increasing order.
Set the determinant of a nonsquare matrix to zero and the determinant
of the empty square matrix to one. Define
\[
 \psi(F):=\sum_{J\subseteq E(F)}\sum_{I\subseteq[r]}
 \left((-1)^{|J|}\cdot\det[M(F,J)\ \ U_I]^2\right).
\]
We use the cancellation between vertex and edge roots of a tree
from Caracciolo, Jacobsen, Saleur, Sokal and Sportiello~\cite{c}.

\begin{lemma}\label{lem:det}
We have $\psi(F)=1$ if $F$ is a forest and $\psi(F)=0$ otherwise.
\end{lemma}
\begin{proof}
Group the rows and columns by connected component of $F$.
A column has entries only in the rows of its own component.
A nonzero term therefore requires equally many columns and rows in each
component. Indeed an excess of columns in any component gives a linear
dependence, and the whole matrix must be square.
For square blocks the determinant squared is the product of their
squared determinants. The sign $(-1)^{|J|}$ also factors by component.
Since the choices of $J$ and $I$ are independent between components,
it suffices to compute the sum for one connected component.

Consider a component with $h$ vertices. It has at most one ground,
since its vertices belong to one separator.
If it contains a cycle it has at least $h$ edges and at most $h$ rows.
Equality between column and row counts forces exactly $h$ edges, no
ground, no edge in $J$ and no unit column from $I$ in this component.
All its columns then have coordinate sum zero, so the determinant vanishes.

Suppose that the component is a tree containing a ground.
Its $h-1$ edges already account for all $h-1$ rows.
Only the ordinary incidence columns can occur.
Their determinant has absolute value one. For $h>1$ expand along the
row of a leaf other than the ground. This row has a single nonzero
entry, equal to $1$ or $-1$, and the remaining matrix belongs to the
tree with that leaf removed. For $h=1$ the matrix is empty.

Finally, a tree without a ground has $h$ rows and needs one extra column.
There are two possibilities.
\begin{itemize}
\item Choose one of the $h$ vertices for a unit column from $I$.
Expansion along this column gives the incidence matrix with that
vertex grounded. Each choice contributes one.
\item Choose one of the $h-1$ edges for $J$.
Replacing it by the two unit columns at its endpoints splits the
matrix into two tree blocks, each with one unit column.
Both blocks have determinant of absolute value one by the preceding
case. Each choice contributes $-1$.
\end{itemize}
The total is $h-(h-1)=1$, also for an isolated vertex.
Multiplying the component sums proves the lemma.
\end{proof}

\subsection{Separating the two sides of a boundary}

We expand the determinant so that all dependence on one side is
contained in a vector of at most $4^r$ coordinates.
For a forest $F$ on the ports and $A,C\subseteq[r]$ with $|A|=|C|$ let
\[
 z_F(A,C):=\sum_{J\subseteq E(F)}\left(
 (-1)^{|J|}\cdot\det M(F,J)[A,*]\cdot\det M(F,J)[C,*]\right).
\]
Here $[A,*]$ restricts a matrix to the rows in $A$ in increasing order.

\begin{lemma}\label{lem:integer}
For each chordal exterior $R$ at $B$, the function $\chi_B(L,R)$ on
chordal sides $L$ is an integer linear combination of the coordinates
of $z_{F_B(L)}$ with coefficients depending only on $B$ and $R$.
\end{lemma}
\begin{proof}
Write $F:=F_B(L)$ and $F':=F_B(R)$.
By \cref{eq:compatibility,lem:det} we have
$\chi_B(L,R)=\psi(F\uplus F')$.
Order the edges of $F$ before those of $F'$.
In the sum for $\psi(F\uplus F')$ fix $J'\subseteq E(F')$ and
$I\subseteq[r]$, and put $N:=[M(F',J')\ \ U_I]$.
If $N$ has more than $r$ columns, every term for this choice is zero.
Otherwise let $r-a$ be its number of columns.
Only $J\subseteq E(F)$ for which $M:=M(F,J)$ has $a$ columns contribute.

For $A\subseteq[r]$ put $\bar A:=[r]\setminus A$ and let $\epsilon_A$
be the sign of the permutation listing $A$ before $\bar A$, each in
increasing order.
Laplace expansion along the first $a$ columns gives
\[
 \det[M\ \ N]=\sum_{|A|=a}
 \left(\epsilon_A\cdot\det M[A,*]\cdot\det N[\bar A,*]\right).
\]
Squaring gives two row sets $A,C$ of size $a$.
Summing over $J$ with its sign yields
\begin{align*}
 &\sum_{J\subseteq E(F)}
 \left((-1)^{|J|}\cdot\det[M(F,J)\ \ N]^2\right)\\
 &\quad=\sum_{|A|=|C|=a}\left(\epsilon_A\epsilon_C\cdot
 \det N[\bar A,*]\cdot\det N[\bar C,*]\cdot z_F(A,C)\right).
\end{align*}
Indeed the product of the two minors of $M$ vanishes by convention
whenever $M$ has a different number of columns.
Multiplying by $(-1)^{|J'|}$ and summing over $J',I$ gives the claimed
linear combination.
\end{proof}

Reducing the identity of \cref{lem:integer} modulo any prime $p$ gives
the functionals required by \cref{lem:transitions}.
Use $v(L):=z_{F_B(L)}$ over $\F_p$ in \cref{sec:reduce}.
There are at most $4^r$ pairs of row sets and at most $2^r$ choices of
$J$ since $|E(F_B(L))|\le r$.
Thus each vector is computable in $2^{O(t)}\poly$ field operations by
\cref{lem:dimension}. Each stored entry has at most $4^t$ members.
The pooling and pairing procedure of \cref{lem:opt} uses at most
$N2^{O(t)}\poly$ field operations for lists of total size $N$,
including the basis expressions for distributing coefficients.

\subsection{Recovering the exact count}

We specify a polynomial set of primes whose product exceeds the number
of possible deletion sets.

\begin{lemma}\label{lem:primes}
For $n\ge1$ the product of the primes at most $64n^2$ exceeds $2^n$.
\end{lemma}
\begin{proof}
Put $m:=64n^2$ and let $L$ be the least common multiple of $1,\ldots,m$.
The central binomial coefficient $\binom{m}{m/2}$ divides $L$.
Indeed, counting multiples of prime powers in the factorials gives
its exponent at a prime $p$ as
\[
 \sum_{i\ge1}\left(\left\lfloor\frac{m}{p^i}\right\rfloor
        -2\left\lfloor\frac{m}{2p^i}\right\rfloor\right).
\]
Each summand is zero or one and vanishes for $p^i>m$.
The sum is at most $\lfloor\log_p m\rfloor$, the exponent of $p$ in $L$.

The largest of the $m+1$ binomial coefficients is the central one,
so $L\ge 2^m/(m+1)$. Only primes at most $\sqrt m$ occur in $L$ with
multiplicity greater than one, and each contributes a power at most $m$.
Thus the product of distinct primes is at least $2^m/((m+1)m^{\sqrt m})$.
Since $\log_2 n\le n-1$, we have $\log_2 m\le6n$ and
$\log_2(m+1)\le 1+6n\le8n^2$.
The base-two logarithm of the product is at least
$64n^2-8n^2-8n\cdot6n=8n^2>n$.
\end{proof}

We now combine the optimization algorithm and the counting tables.

\mainresult*
\begin{proof}
Use \cref{lem:time} to obtain a minimum solution $M$, and let $d:=|M|$.
On failure return count zero. The empty graph and $k=0$ were handled
in \cref{sec:reduction}.

Fix a prime $p\le64n^2$. Apply \cref{sec:compress} once to the entire
input graph with this fixed $M$.
At a leaf with deleted set $Z_0$, count residual solutions of size
$s:=d-|Z_0|$. A negative size contributes zero. An empty host contributes
one if $s=0$ and zero otherwise.
For a nonempty host construct all lists without stopping early, removing
duplicate masks. Count the solutions of size $s$ respecting the lists
by summing the root coefficients over all root masks of that size.
An empty list gives contribution zero.

By \cref{lem:partition} every minimum solution reaches a unique leaf
and restricts there to a minimum residual solution.
Such a solution is inclusion-minimal, so \cref{lem:coverage} guarantees
all its masks. Conversely every residual solution counted at that size
extends to a solution of size $d$.
The root test in \cref{eq:countinv} and \cref{lem:transitions} therefore
give the desired count modulo $p$ after summation over the leaves.

By \cref{lem:outer} with $\lambda=1$ and $x=1/29$, the complete searches
have at most $x^{-k}w_1^k\poly$ nodes outside the initial arm searches,
since each node has weight at least $x^k$.
This also bounds the sum of all list sizes.
The arm searches take $65^k\poly$ time, and $t\le k+1$ at every leaf.
Thus the total time for one prime is $2^{O(k)}\poly$.

Enumerate the primes by trial division. By \cref{lem:primes} their
product exceeds $2^n$, an upper bound on the count.
The Chinese remainder theorem therefore recovers the exact count as the
least nonnegative integer with the computed residues.
There are only polynomially many primes of polynomial size, so the
reconstruction takes polynomial time and the overall bound follows.
\end{proof}

\end{document}